\documentclass[11pt]{article}
\usepackage[a4paper,margin=28mm,top=26mm,bottom=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Log-periodic Green extremals and ordered defect bounds for matrix corona inverses},pdfauthor={Rui Hao}}
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\R}{\mathbb R}
\newcommand{\K}{\mathsf K}
\newcommand{\U}{\mathcal U}
\newcommand{\D}{\mathbb D}
\newcommand{\T}{\mathbb T}

\newcommand{\bp}{\bar\partial}
\newcommand{\Ag}{\operatorname{AGM}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\HH}{\mathbb H}

\allowdisplaybreaks[2]
\title{Log-periodic Green extremals and ordered defect bounds for matrix corona inverses}
\author{Rui Hao}
\date{}
\begin{document}
\maketitle
\begin{abstract}
A geometric staircase bounds the cumulative mass of a positive measure on the real half-line. A second constraint bounds its Green potential in the right half-plane. We prove that the maximal inverse first moment, divided by the square root of the potential bound, is periodic in the logarithm of that bound and nonconstant for every integer radix \(q\ge2\). The proof separates two phases by sweeping an elliptic equilibrium onto a ray. For \(q=10\) we bracket the first strict effect of removing one step of the staircase. We also compute an exact one-sided derivative for a related two-band problem. The same Green extremum gives the asymptotic value of a finite product problem and an upper estimate for the norm of a bounded analytic left inverse with prescribed ordered defects. The product limit is two-sided; the matrix estimate is one-sided.
\end{abstract}

\section{The extremal problem}

A bounded analytic matrix on the disk can have well-conditioned columns at every point and still admit no analytic left inverse of comparably small norm. Treil's codimension-one examples illustrate this distinction \cite{treil}. We study a finer constraint: each ordered eigenvalue of the defect matrix has its own ceiling. When many consecutive ceilings coincide and then drop geometrically, the resulting pole count leads to the scalar problem below.

Write \(\HH=\{z:\Re z>0\}\) and
\[
G(z,w)=\log\left|\frac{z+\bar w}{z-w}\right|,\qquad
g(x,y)=G(x,y),\qquad \U^\nu(z)=\int G(z,w)\,d\nu(w).
\]
The letters \(x,y\) denote positive real numbers. Set \(G(w,w)=+\infty\). Fix an integer \(q\ge2\), and put
\[
 A_q(x)=\sum_{\substack{\ell\in\mathbb Z\\ q^\ell\le x}}q^{2\ell},
 \qquad J(\nu)=2\int_0^\infty y^{-1}\,d\nu(y).
\]
For \(c>0\), define
\begin{equation}\label{eq:V}
 V_q(c)=\sup_{\nu\ge0}\{J(\nu):\ 
 \nu((0,x])\le A_q(x),\ \U^\nu(x)\le c\ \text{for every }x>0\}.
\end{equation}
Here \(\nu\) is a Borel measure on \((0,\infty)\). The second constraint excludes atoms. It also bounds \(\U^\nu\) throughout \(\HH\), since \(G(z,y)\le g(\Re z,y)\).

\begin{theorem}\label{th:period}
The maximum in \eqref{eq:V} is attained. The function \(V_q\) is finite, positive, nondecreasing and concave. It satisfies
\[
 V_q(q^2c)=qV_q(c).
\]
The continuous function \(s\mapsto e^{-s/2}V_q(e^s)\) has period \(2\log q\) and is nonconstant for every integer \(q\ge2\).
\end{theorem}

Scaling by itself permits a constant normalized value. Section~\ref{sec:phase} proves strict separation, including the case \(q=2\), where the two bounds differ by just over \(0.01\). The argument uses a measure with infinitely many low bands and a compensating change of density on a ray. Section~\ref{sec:cap} tests one individual constraint, and Section~\ref{sec:two} gives a sharp derivative for two prescribed bands.

\paragraph{The matrix estimate.}
Let \(d_1,d_2,\ldots\) be the concatenation, for \(\ell=1,2,\dots\), of blocks of length \(q^{2\ell}\) with value \(q^{-2\ell}\). For an analytic \(F:\D\to\mathbb C^{m\times n}\), \(m\ge n\), require at every \(z\in\D\)
\[
 \tfrac12 I\le F(z)^*F(z)\le I,\qquad
 \lambda_i(I-F(z)^*F(z))\le d_i\quad(1\le i\le n),
\]
with eigenvalues in decreasing order. In fact \(d_1\le1/4\), so the lower matrix inequality follows from the caps. Define
\[
 C_{n,q}=\sup_{m\ge n,F}\ \inf\{\|L\|_\infty:\ L\in H^\infty(\D;\mathbb C^{n\times m}),\ LF=I\}.
\]
We use the operator norm and natural logarithms. Set
\[
 K_n=\sum_{i=1}^n-\log(1-d_i),\qquad T_n=\log K_n.
\]
Each complete block contributes at least one to \(K_n\). For all sufficiently large \(n\), choose the unique power \(u=q^j\) with \(1\le c_n=T_n/(2u^2)<q^2\).

\begin{theorem}\label{th:matrix}
For fixed \(q\) and \(n\to\infty\),
\begin{equation}\label{eq:matrix}
 \log C_{n,q}\le \frac{K_n+T_n}{2}+u V_q(c_n)+o(u).
\end{equation}
\end{theorem}
Equivalently, the correction in the upper estimate is \(\sqrt{T_n}\, V_q(c_n)/\sqrt{2c_n}\).
Section~\ref{sec:matrix} proves this bound by introducing a half-plane resolvent into the Green identity and Hardy space duality method of Treil and Wick \cite{tw}. Its poles may move with the disk variable. The limiting coefficient is exact for the scalar products in Theorem~\ref{th:product}. A matching lower bound for \eqref{eq:matrix} would require realizing the scalar extremizers by analytic matrix data.

\section{Compactness and a finite product limit}\label{sec:finite}
For any feasible \(\nu\), evaluation at \(x=\sqrt{q}\,a\) yields
\begin{equation}\label{eq:local}
 \nu([a,qa])\le c/\log\frac{\sqrt q+1}{\sqrt q-1}.
\end{equation}
Together with \(A_q(x)\le x^2/(1-q^{-2})\), this gives
\[
 \int_{(0,r)}\frac{d\nu(y)}y=O_q(r),\qquad
 \int_{(R,\infty)}\frac{d\nu(y)}y=O_q(c/R)
\]
by summing over geometric intervals. A maximizing sequence has a vaguely convergent subsequence on \((0,\infty)\). The potential bound passes to the limit by lower semicontinuity. The mass bound follows by testing open intervals \((0,x+\epsilon)\) and using right continuity of \(A_q\). The two tail bounds give convergence of \(J\). A small smooth positive density supported in \((1,q)\) gives strict positivity. The feasible sets are nested, and convex combinations at two budgets prove concavity, hence continuity in the interior. The bijection \(\nu\mapsto q^2(y\mapsto qy)_*\nu\) multiplies the budget by \(q^2\) and the moment by \(q\). This proves Theorem~\ref{th:period} except for nonconstancy.

For \(u=q^j\), \(j\ge1\), let \(\mathcal Y_u(c)\) consist of finite arrays of distinct numbers \(y_i\ge q/u\) with
\[
 \frac1{u^2}\#\{i:y_i\le x\}\le A_q(x)\quad(x>0),\qquad
 \frac1{u^2}\sum_{k\ne i}g(y_i,y_k)\le c\quad(\text{each }i).
\]
These arrays use the limiting staircase, not a finite list of matrix slots. The omitted diagonal corresponds to removing the zero factor when taking a residue. Indeed, for \(P(w)=\prod_i (y_i-w)/(y_i+w)\), the second sum before division by \(u^2\) is \(-\log|2y_iP'(y_i)|\). Related products occur in rational separation on intervals \cite{bt}; here the constraints are on the residues and the ordered zeros.
\begin{theorem}\label{th:product}
For every \(c>0\),
\[
 \lim_{j\to\infty}\ \sup_{Y\in\mathcal Y_{q^j}(c)}
 \frac1u\log\prod_{y_i\in Y}\frac{y_i+u^{-1}}{y_i-u^{-1}}= V_q(c),
 \qquad u=q^j .
\]
The convergence is uniform on compact subintervals of \((0,\infty)\).
\end{theorem}
\begin{proof}
Put \(\nu_u=u^{-2}\sum_i\delta_{y_i}\). Testing at any node in \([a,qa]\) bounds its mass by \(u^{-2}+c/\log((q+1)/(q-1))\). Thus the same tail estimates hold uniformly for bounded \(c\), with \(1+c\) in place of \(c\). The expansion of \(\log((1+t)/(1-t))\) at \(0\), with \(t\le1/q\), gives
\[
 \frac1u\log\frac1{P(1/u)}=J(\nu_u)+O_q\left(u^{-2}\int y^{-3}\,d\nu_u\right)
 =J(\nu_u)+O_q(u^{-1}).
\]
The last estimate uses the cumulative bound on dyadic intervals starting at \(q/u\).

For a vague limit \(\nu\), take \(x\in\supp\nu\) and nodes \(y_{i(u)}\to x\). Test with \(\min(g,M)\) times a continuous compactly supported cutoff between zero and one. The truncated kernel is continuous even on the diagonal, whose extra cost is at most \(M/u^2\). Taking limits and then exhausting the kernel proves \(\U^\nu(x)\le c\). On each bounded gap of the support, every kernel with pole outside the gap is convex there, since
\[
 \partial_x^2g(x,y)=4xy/(x^2-y^2)^2.
\]
Integrating its chord bound gives the same inequality throughout the gap. On exterior intervals the kernels are monotone. This proves the upper limit.

For the reverse inequality first truncate a near optimizer to a compact subinterval of \((0,\infty)\), then multiply it by \(1-\epsilon\) and average its dilations \(y\mapsto e^s y\) over \(0\le s\le\epsilon\). The new measure \(\sigma\) has bounded density on a compact interval \([a,b]\), cumulative bound \((1-\epsilon) A_q\), and potential at most \((1-\epsilon)c\). The moment loss tends to zero as the truncation is removed and \(\epsilon\downarrow0\).

Take the leftmost quantiles of \(\sigma\) at levels \(i/u^2\), \(1\le i\le \lfloor u^2\sigma([a,b])\rfloor\). Their cumulative discrepancy is at most \(u^{-2}\), always from below. They are separated by at least \(1/(u^2\|\sigma'\|_\infty)\), where \(\sigma'\) denotes the density. For fixed \(i\) truncate \(g(y_i,\cdot)\) at \(M=3\log u\). On \([a,b]\) this changes no off-diagonal sample for large \(u\), and the truncated function has total variation at most \(2M\). Integration by parts bounds its quadrature error by \(3M/u^2\), which fits inside \(\epsilon c\). The nodes are therefore admissible, and their moments tend to \(J(\sigma)\). This proves pointwise convergence. Monotonicity in \(c\) and continuity of the limit give uniform convergence on compact intervals by subdivision.
\end{proof}
\section{Prescribed bands: equilibrium by linear period equations}
Let \(E=\bigcup_{j=1}^m[a_j,b_j]\), \(0<a_1<b_1<a_2<\cdots <b_m\). Set \(e_{2j-1}=a_j^2,\ e_{2j}=b_j^2\) and \(W(z)=\sqrt{\prod_{i=1}^{2m}(z-e_i)}\), with cuts on the squared bands and \(W(z)\sim z^m\). There is exactly one monic degree-\((m-1)\) polynomial \(P\) satisfying
\begin{equation}
\int_{b_j^2}^{a_{j+1}^2}\frac{P(t)}{\sqrt t\,|W(t)|}\,dt=0,\qquad 1\le j<m.
\label{eq:gaps}
\end{equation}
Indeed, the homogeneous linear system on polynomials of degree at most \(m-2\) has trivial kernel: a nonzero solution must change sign once in each open gap. Existence follows by dimension, and the same sign argument gives a simple root of \(P\) in every gap.

Let \(\mu_*\) be the probability with density
\begin{equation}
\frac{d\mu_*}{dx}(x)=\frac{D |P(x^2)|}{\pi |W(x^2)|},\quad x\in E ,
\label{eq:density}
\end{equation}
where \(D>0\) normalizes the mass. The Cauchy transform \(\int_E 2y\,(z-y^2)^{-1}d\mu_*(y)\) equals \(DP(z)/W(z)\): both decay at infinity, and the jump across each cut equals the density jump by the Cauchy integral formula. The signs of \(P\) and the boundary values of \(W\) alternate together. Square-root edge singularities are integrable, and contours of radius \(\varepsilon\) at endpoints contribute \(O(\sqrt\varepsilon)\). In the gaps, differentiation gives \((\U^{\mu_*})'(x)=-DP(x^2)/W(x^2)\). In band interiors the derivative is the negative real principal value of that transform, which vanishes. Logarithmic integrability against the inverse square-root edge density gives continuity through the endpoints. The gap integrals \eqref{eq:gaps} therefore give one common potential level \(h_*\) on \(E\). For every probability \(\nu\) on \(E\), Tonelli yields \(\int_E \U^\nu\,d\mu_*=h_*\), hence \(\inf_E\U^\nu\le h_*\), attained by \(\mu_*\).

Write \(\K(k)=\int_0^{\pi/2}(1-k^2\sin^2\theta)^{-1/2}d\theta\) for the complete elliptic integral with modulus \(k\). For \(m=1,\ a_1=1,\ b_1=b>1\), \(P=1\). Normalizing \eqref{eq:density} by \(x^2=1+(b^2-1)\sin^2\theta\) gives \(D=\pi b/\K(k')\), \(k=1/b\) and \(k'=\sqrt{1-k^2}\). Integrating the derivative from \(0\) to \(1\) gives
\[
h_*=\pi\K(k)/\K(k'),\qquad
2\int_E y^{-1}d\mu_*(y)=D/b=\pi/\K(k').
\]
For the moment formula, evaluate the negative transform at \(z=0\). Equivalently, by Gauss's identity \cite{dlmf}, with \(M(t)=\Ag(1,t)\),
\begin{equation}\label{eq:agm}
 h_*=\pi M(k)/M(k'),\qquad J(\mu_*)=2M(k).
\end{equation}
On a general interval \([a,b]\) use \(k=a/b\): the level is unchanged and the moment becomes \(2M(k)/a\). The potential is at most \(h_*\) everywhere by monotonicity outside the interval.

\section{Two distinct phases at every radix}\label{sec:phase}
A charge below \(1\) can be added without increasing the potential on \([1,\infty)\) if we remove its sweep onto that ray. The resulting gain in the objective is explicit.

\begin{lemma}\label{lem:sweep}
For \(0<t<1\) let \(F_0(t)=t/\sqrt{1-t^2}\). On \(x>1\) define
\[
 dT_c(x)=\frac{2c\,dx}{\pi^2\sqrt{x^2-1}},\qquad
 dB_t(x)=\frac{2t\sqrt{1-t^2}\,dx}{\pi(x^2-t^2)\sqrt{x^2-1}}.
\]
The potential of \(T_c\) is \(c\) on \([1,\infty)\) and \((2c/\pi)\arcsin x\) below \(1\). Moreover,
\[
 g(x,t)-\U^{B_t}(x)=
 \begin{cases}g(F_0(x),F_0(t)),&0<x<1,\\0,&x\ge1,\end{cases}
 \quad
 J(T_c)=2c/\pi,\quad 2/t-J(B_t)=2/F_0(t).
\]
For any \(Q>0\), the positive measure
\[
 d\lambda_Q(x)=\frac{2Q\,dx}{\pi x^2\sqrt{x^2-Q^2}},\qquad x>Q,
\]
has mass \(2/(\pi Q)\) and residual
\begin{equation}\label{eq:res}
 2/y-\U^{\lambda_Q}(y)=
 \begin{cases}2\sqrt{1-y^2/Q^2}/y,&y<Q,\\0,&y\ge Q.\end{cases}
\end{equation}
\end{lemma}
\begin{proof}
The transforms \(\int 2y(z-y^2)^{-1}\,d\nu(y)\) of \(T_c\) and \(B_t\) are respectively
\[
 \frac{-2c}{\pi\sqrt{1-z}},\qquad
 \frac{2t}{z-t^2}\left(1-\frac{\sqrt{1-t^2}}{\sqrt{1-z}}\right).
\]
Substitute \(y^2=1+s^2\) and integrate the partial fractions on \(s>0\), taking the branch positive at zero. Negating the values at zero gives the moments. The potential derivative is the negative real boundary value at \(z=x^2\). For \(T_c\), integrate from \(x=0\). For the difference of the point charge and \(B_t\), the derivative below \(1\) away from \(t\) is
\[
 -\frac{2t\sqrt{1-t^2}}{(x^2-t^2)\sqrt{1-x^2}}
 =\partial_x g(F_0(x),F_0(t)).
\]
Both functions vanish at zero, and their difference extends continuously across \(t\) because the logarithmic singularities cancel. The common limit at \(1\) is zero and the difference of the original potentials has zero derivative above \(1\). The square-root endpoint densities ensure continuity by local integration of the logarithm. For \(Q=1\), divide the identity by \(t\) and let \(t\downarrow0\). The densities \(dB_t/t\) converge to \(d\lambda_1\) and are dominated by twice this density for small \(t\). Integrating by \(x=\sec\theta\) gives the mass. Dilation by \(Q\) with mass factor \(1/Q\) completes the proof.
\end{proof}

\paragraph{Upper comparison.}
Pairing \eqref{eq:res} for \(Q=q\) with any feasible measure yields
\[
 V_q(c)\le 2c/(\pi q)+2 S_q,\qquad
 S_q=\sqrt{1-q^{-2}}+q^{-1}\sqrt{1-q^{-4}}+\frac1{q(q-1)} .
\]
Indeed the residual is nonnegative and decreasing. Layer cake bounds its integral by the value for the filled staircase \(\sum_{\ell<1}q^{2\ell}\delta_{q^\ell}\); we retain the first two terms exactly and bound the remaining square roots by one. Thus
\begin{equation}\label{eq:up}
 \frac{V_q(c_+)}{\sqrt{c_+}}\le 4\sqrt{\frac{S_q}{\pi q}},
 \qquad c_+=\pi q S_q.
\end{equation}
For \(q\ge7\), this is at most \(4/\sqrt{\pi(q-1)}\). In contrast, the equilibrium probability on \([1,\sqrt2]\) is feasible at \(c=\pi\), and has moment
\(2M(1/\sqrt2)\ge 2\cdot 2^{-1/4}>5/3>4/\sqrt6\).
This proves strict separation for these radices.

\paragraph{A lower comparison for \(2\le q\le6\).}
Set
\[
 a=1/q,\quad b=1.1a,\quad e_0=1.001,\quad d=e_0 a^2,\quad
 m_0=\frac1{q^2(q^2-1)},\quad r=\log\frac{q+e_0}{q-e_0}.
\]
Take a measure \(\mu\) on \((0,1)\) with two parts:
\begin{itemize}
\item[$\bullet$] On \([a,b]\), pull the equilibrium probability of
\([F_0(a),F_0(b)]\) back by \(F_0\) and multiply it by \(a^2\).
\item[$\bullet$] On each interval \([q^{-j},e_0q^{-j}]\), \(j\ge2\), put uniform mass \(q^{-2j}\). These intervals together have mass \(m_0\).
\end{itemize}
Write \(B\mu=\int B_t\,d\mu(t)\), \(k=F_0(a)/F_0(b)\) and \(h=\pi M(k)/M(\sqrt{1-k^2})\). Our test measure is
\[
 \nu=T_c-B\mu+\mu.
\]
All decimals below are rational constants. For the budgets in Table~\ref{tab:phases}, the following inequalities hold:
\begin{align}
 \frac{\pi}{c}\big(a^2F_0(b)+m_0F_0(d)\big)&<\tfrac12,
 &\frac{2c}{\pi^2}\log(2q)&<\tfrac35, \label{eq:tail}\\
 (2c/\pi)\arcsin d+a^2r+m_0(1+\log 4004)&<0.9c,
 & c_{\rm req}:=\frac{a^2h+m_0r}{1-(2/\pi)\arcsin b}&<c.\label{eq:low}
\end{align}
The first bound controls \(d(B\mu)/dT_c\): the density ratio is largest at the left edge \(x=1\). The caps below \(1\) follow directly from the locations and masses. For \(q^i\le x<q^{i+1}\), \(i\ge0\), the mass through \(x\) is at most
\[
 \frac1{q^2-1}+\frac{2c}{\pi^2}\operatorname{arcosh}(q^{i+1})
 \le \frac1{q^2-1}+\frac35(i+1)\le A_q(x).
\]
On the ray the potential is \(c\). Below \(1\), Lemma~\ref{lem:sweep} gives
\[
 \U^\nu(x)=(2c/\pi)\arcsin x+\int g(F_0(x),F_0(t))\,d\mu(t).
\]
The integrand is at most \(g(x,t)\), because \(F_0(x)/x\) increases. Between distinct occupied intervals the kernel is at most \(r\). On a short interval with endpoints \(l,e_0l\) its average against the uniform probability is at most \(1+\log(4e_0/(e_0-1))\): replace the numerator by \(2e_0l\) and integrate the denominator logarithm, whose negative average is largest at the midpoint. Thus the first inequality of \eqref{eq:low} controls every short interval. The second controls \([a,b]\) by its equilibrium level. The chord argument of Section~\ref{sec:finite} applies on all remaining gaps.

Finally \(J(\nu)=2c/\pi+\int 2/F_0(t)\,d\mu(t)\). Formula \eqref{eq:agm} on the first band and the right endpoints on the smaller bands yield
\begin{equation}\label{eq:lower}
 V_q(c)\ge \frac{2c}{\pi}+2a\sqrt{1-a^2}\,M(k)+\frac{2\sqrt{1-d^2}}{e_0q(q-1)} .
\end{equation}
\begin{table}[ht]
\centering
\caption{Strict bounds at two phases. The displayed inequalities use the normalization \(V_q(c)/\sqrt c\).}\label{tab:phases}
\smallskip
\begin{tabular}{ccccc}\hline
\(q\)&\(c\)&\(c_{\rm req}<\)&\(V_q(c)/\sqrt c>\)&\(V_q(c_+)/\sqrt{c_+}<\)\\\hline
2&1.780&1.7777&2.182&2.171\\
3&0.641&0.6405&1.667&1.564\\
4&0.334&0.3338&1.451&1.288\\
5&0.206&0.2051&1.330&1.120\\
6&0.139&0.1388&1.255&1.004\\\hline
\end{tabular}
\end{table}

\paragraph{Arithmetic verification.}
Table~\ref{tab:phases} compares \eqref{eq:lower} with \eqref{eq:up}. For reproducibility we specify the enclosures for the table and \eqref{eq:tail}--\eqref{eq:low}. Round each operation outwards to multiples of \(10^{-32}\); use integer square roots for radicals and bracket \(M\) by the geometric and arithmetic iterates after five steps. Compute \(\pi\) by \(16\arctan(1/5)-4\arctan(1/239)\), with 40 alternating terms and the next-term bound. For \(\arcsin x\) sum 46 terms and bound the omitted part by the last term times \(x^2/(1-x^2)\). For logarithms extract powers of two and use \(2\operatorname{arctanh}t=\log((1+t)/(1-t))\) with 60 terms and remainder at most \(2t^{121}/(1-t^2)\). The script \texttt{check\_phases.py} implements these rational comparisons. The strict gaps complete the proof of Theorem~\ref{th:period}.

\section{When one step matters: the decimal staircase}\label{sec:cap}
Remove just the plateau constraint \(1\le x<q\) in \eqref{eq:V}, equivalently remove \(\nu((0,q))\le A_q(1)=q^2/(q^2-1)\) while retaining the other plateaus, and write \(\widetilde V_q\) for the relaxed value. Let
\[
c_{\rm on}=\inf\{c>0:\widetilde V_q(c)>V_q(c)\}.
\]
This definition does not presume that the strict inequality persists once it holds. 
\begin{theorem}
At \(q=10\), \(133.95\le 100c_{\rm on}\le 231.75\). The factor \(100\) places the result at the equivalent cap on the next geometric plateau, \(10\le x<100\).
\end{theorem}

\begin{proof}
\textit{Lower bound.} Take \(E=[1,q]\), with its probability equilibrium \(\mu_E\) of level \(c_E\) and moment \(W_E=2\int y^{-1}d\mu_E(y)\). Put \(L=(0,1)\), \(M_0=[1,q)\), \(H=[q,\infty)\). Testing the potential inequality against \(\mu_E\) gives
\[
  c\ge c_E\nu(M_0)+\int_L\U^{\mu_E}\,d\nu.
\]
If \(\nu(L)+\nu(M_0)\ge A_q(1)\), use that \(c_E-\U^{\mu_E}(y)\) is nonnegative and decreasing on \(L\). The low cumulative constraint implies that the integral of every nonnegative decreasing function on \(L\) is bounded by its integral against the fully filled staircase \(\sum_{j\ge1}q^{-2j}\delta_{q^{-j}}\). This follows from layer cake, using the constraint on initial intervals. Thus
\[
 c\ge c_E+\sum_{j\ge1}q^{-2j}\U^{\mu_E}(q^{-j})
   \ge c_E+W_E/(q^3-1),
\]
by \(g(x,y)\ge 2y/x\) for \(0<y<x\). This applies to the relaxed problem too, since the low cumulative bound was not removed. At \(q=10\), \eqref{eq:agm} with \(k=1/10\) puts the last expression between \(1.33951287\) and \(1.33951288\).

\textit{Upper certificate for the unrelaxed value.}
Choose \(b=1/k<q\) and \(c=\pi\K(k)/\K(k')\). On \([1,b]\) use the dual positive measure \(\omega_b\) with density
\[
 \frac{2b/x^2-2/b}{\pi\sqrt{(x^2-1)(b^2-x^2)}} .
\]
Its transform \(\int 2y\,(z-y^2)^{-1}d\omega_b(y)\) is
\[
 2/z+(2b/z-2/b)/\sqrt{(z-1)(z-b^2)}
\]
with branch asymptotic to \(z\); this follows from the arcsine Cauchy transform and partial fractions. Therefore \(R_b(y)=2/y-\U^{\omega_b}(y)\) equals a constant \(\alpha_b\) on \([1,b]\), and decreases to zero beyond \(b\). The limit follows from compact support. In particular \(0<\alpha_b<2\), since \(R_b(1)=2-\U^{\omega_b}(1)\). Pairing with the equilibrium on \([1,b]\) gives \(\alpha_b+c\omega_b(E)=W(c)=\pi/\K(k')\), with \(E=[1,b]\). The same transform at infinity gives \(\int x\,d\omega_b=1-k\).

Write \(J_I=2\int_I y^{-1}d\nu(y)\). Since \(g(x,y)\ge 2x/y\) on \([1,b]\times H\), pairing with \(\omega_b\) yields
\[
 J_{M_0}+J_H\le\alpha_b\nu(M_0)+c\omega_b(E)+kJ_H.
\]
Since \(2/y-\alpha_b\) is positive decreasing on \(L\), the filled staircase estimate and the original cap give \(J_L+\alpha_b\nu(M_0)\le\alpha_b+2/(q-1)\). The dual measure in Lemma~\ref{lem:sweep} has potential \(2/y\) on \(H\), so \(J_H\le 2c/(\pi q)\). Consequently
\begin{equation}
 V_q(c)\le W(c)+\frac{2}{q-1}+\frac{2ck}{\pi q}.
\label{eq:capupper}
\end{equation}

\textit{Relaxed feasible measure.} For \(q=10\) set \(\ell_1=1/10,\ell_2=1/100\). Give the slab \([\ell_j,(1+10^{-3})\ell_j]\) uniform mass \(\ell_j^2\), and denote their sum by \(\mu_L\). Use the ray measure and sweep from Lemma~\ref{lem:sweep}, taking
\(\nu=T_c-B\mu_L+\mu_L\). The ratio of the subtracted density to that of \(T_c\) is bounded by
\(\pi\int t(1-t^2)^{-1/2}d\mu_L(t)/c<0.002\) at \(k=0.45\), so the tail remains nonnegative. On \([1,\infty)\) the potential is \(c\). On either low slab, the slab's own contribution is at most \(m(1+\log(4r/h))\), with mass \(m\), right endpoint \(r\) and length \(h\); integrating \(\log|x-y|\) on the slab gives the worst self-term at its midpoint. This self-bound is \(<0.0931\); the cross-slab contribution is \(<0.0021\) and the base \(T_c\) contributes \(<0.149\). On gaps the potential is convex (\(\partial_x^2g=4xy/(x^2-y^2)^2\)); continuity at slab endpoints and at \(1\) then shows feasibility on all of \(L\). The low cumulative constraints hold by construction. For \(10^m\le x<10^{m+1}\), \(m\ge1\), the mass is bounded by \(0.0101+(2c/\pi^2)\operatorname{arcosh}(10^{m+1})<10^{2m}\), as \(\operatorname{arcosh}(10^{m+1})<3(m+1)\). These are all other required caps. Its moment is at least
\begin{equation}
 \frac{2c}{\pi}+\sum_{j=1,2}\frac{2\ell_j}{1+10^{-3}}
                          \sqrt{1-(1+10^{-3})^2\ell_j^2}.
\label{eq:caplower}
\end{equation}
Here the tail moment of \(T_c\) is \(2c/\pi\), and the net increase per low unit mass at \(t\) is \(2\sqrt{1-t^2}/t\).

For \(k=9/20\), five outward-rounded AGM steps (\cite{dlmf}) give \(2.31742525<c<2.31742526\), an upper bound \(1.68391\) for \eqref{eq:capupper}, and a strict lower bound \(1.69409\) for \eqref{eq:caplower}. Use \(W=2\,\operatorname{AGM}(1,k)\), \(c=\pi\,\operatorname{AGM}(1,k)/\operatorname{AGM}(1,k')\). Consequently the relaxed value strictly exceeds the original one at this test point. Combining the two bounds and dilating by \(q^2\) proves the assertion.
\end{proof}

The exact onset of the original cap, its behavior after onset, and differentiability of the original value at onset are not resolved here. The cap bracket and the two-band slope answer different questions.

\section{A sharp one-sided transition for two prescribed bands}\label{sec:two}
Let \(m=2\), \(E_1=[a_1,b_1]\), \(E_2=[a_2,b_2]\), \(P(t)=t-\gamma\) as in \eqref{eq:gaps}. Define
\[
s(\beta)=\sup_{\substack{\nu\ \mathrm{probability\ on}\ E\\ \nu(E_1)\le\beta}}
                  \inf_{x\in E}\U^\nu(x),\qquad \alpha_*=\mu_*(E_1).
\]
The objective here is a maximin potential on a prescribed set, in contrast to the moment in \eqref{eq:V}. The critical cap is the equilibrium mass \(\alpha_*\).
\begin{theorem}[Two-band cap]
Define \(J=\int_{b_1}^{a_2}|W(x^2)|^{-1}\,dx\) and put
\[
r(x)=\frac{1}{DJ}\left(\frac{1}{\gamma-x^2}
       -\int_E\frac{d\mu_*(y)}{\gamma-y^2}\right),
\qquad M=-r(a_2)>0.
\]
For \(0\le\beta\le1\), \(s(\beta)=h_*\) for \(\beta\ge\alpha_*\), and
\(h_*-s(\beta)\ge(\alpha_*-\beta)/M\) for \(\beta<\alpha_*\). Moreover,
\begin{equation}
h_*-s(\alpha_*-\delta)=\delta/M+o(\delta)\qquad (\delta\downarrow0).
\label{eq:slope}
\end{equation}
The left derivative of \(s\) is \(1/M\); its right derivative is zero.
\end{theorem}
\begin{proof}
The signed measure \(w=r\mu_*\) has zero total mass. With \(b_0=\int_E(\gamma-y^2)^{-1}\,d\mu_*(y)\), its transform is
\[
 \frac{-1-b_0(z-\gamma)}{J W(z)}
\]
by the same jump argument as above. In the gap \(W(x^2)=-|W(x^2)|\), and \eqref{eq:gaps} gives \(\U^w(a_2)-\U^w(b_1)=-1\). It is constant on either band, and \(\int\U^w\,d\mu_*=\int\U^{\mu_*}\,dw=0\); hence \(\U^w=\mathbf1_{E_1}-\alpha_*\) on \(E\). The function \(x\mapsto1/(\gamma-x^2)\) is positive on the first band and negative and strictly increasing on the second. Its minimum is attained at \(a_2\). Its nonconstant centered version has negative minimum.

For a probability \(\nu\), put \(m_\nu=\inf_E\U^\nu\), \(f=\U^\nu-m_\nu\ge0\) and \(\epsilon=h_*-m_\nu=\int f\,d\mu_*\). Symmetry of the kernel gives
\begin{equation}
 \alpha_*-\nu(E_1)=-\int f r\,d\mu_*\le M\epsilon .
\label{eq:dual}
\end{equation}
The integrals are valid even for atomic \(\nu\), because \(\int_E\U^\nu d\mu_*=h_*\) and \(r\) is bounded. This proves the loss bound. The free equilibrium attains \(h_*\) above the cap.

For sharpness we first realize signed variations with nearly all of their potential excess concentrated at \(a_2\). Here is the required density argument. On \(E\), any function \(x p(x^2)+d\), \(p\) polynomial, can be realized as \(\U^\sigma\) for a signed \(\sigma\) with bounded continuous ratio \(d\sigma/d\mu_*\). Its derivative is a polynomial \(Q(x^2)\). Choose a polynomial \(B\) so the transform \(-Q(z)+B(z)/W(z)\) decays at infinity, by canceling the polynomial part. The jump across the cuts gives the required density and its bandwise derivative is \(Q(x^2)\). Two free coefficients of \(B\) remain (degrees zero and one). Adding a multiple of \(1/W\) changes the band-to-band constant difference by a nonzero multiple of \(J\). Adding a multiple of \(P/W\) changes both band constants equally by a nonzero amount. These choices match the prescribed potential on both bands. The ratio of the jump density to \eqref{eq:density} remains bounded since \(\gamma\) lies in the open gap.

Functions \(x p(x^2)+d\) are uniformly dense in continuous functions on \(E\) by polynomial approximation after the change \(t=x^2\). Approximate nonnegative continuous bumps near \(a_2\). Subtract the minimum of each approximant and divide by its positive \(\mu_*\)-mean. The resulting functions \(f_j\) satisfy \(f_j\ge0,\ \min_E f_j=0,\ \int f_j\,d\mu_*=1\); by choosing the errors small relative to the bump means, \(-\int f_j r\,d\mu_*\to M\). Realize \(f_j-1=\U^{\sigma_j}\) as above. The zero \(\mu_*\)-mean gives \(\sigma_j(E)=0\) by symmetry. For each fixed \(j\), the density bound gives \(\mu_*+t\sigma_j\ge0\) for sufficiently small positive \(t\). Its worst potential is \(h_*-t\); its first-band mass is \(\alpha_*-m_j t\), with \(m_j=-\int f_j r\,d\mu_*\). For \(m_j>0\), take \(t=\delta/m_j\). For each fixed \(j\) this is legal for all sufficiently small \(\delta\). Combined with \eqref{eq:dual}, this bounds the lower and upper limits of the loss divided by \(\delta\) by \(1/M\) and \(1/m_j\). Let \(j\to\infty\). This order of limits gives the derivative, not exact linearity on an interval.
\end{proof}

\section{Analytic inversion under ordered defect caps}\label{sec:matrix}
We prove Theorem~\ref{th:matrix}. Transpose the data without conjugating: \(A=F^{\mathsf T}\). A right inverse of \(A\) transposes to a left inverse of \(F\) with the same norm. Write
\[
 H=AA^*,\quad D=I-H,\quad \Phi=A^*H^{-1},\quad \Pi=I-\Phi A,
 \qquad K=K_n,\quad T=T_n.
\]
Thus \(\Pi\) projects orthogonally onto \(\ker A\), and the ordered eigenvalues of \(D\) obey the original caps. We first dilate the disk variable by a factor less than one, so all data are smooth up to the circle. All constants below are independent of the dilation and of \(m\).

\subsection{Two energy estimates}
Write \(d\omega=(2/\pi)\log(1/|z|)\,dA_{\rm area}(z)\), a probability measure on \(\D\). With normalized circle measure \(dm\), Green's formula reads
\[
 \int_\D \partial\bp v\,d\omega=\int_\T v\,dm-v(0).
\]
Fix an analytic polynomial vector \(p\) with \(\|p\|_{H^2}=1\). Our auxiliary function in the right half-plane is
\[
 f_z(w)=uw\,\Pi A'^*(I-u^2w^2D)^{-1}p,\qquad t=1/u.
\]
All matrix factors are evaluated at \(z\). The target \(f_z(t)\) equals \(\bp(\Phi p)(z)\), by differentiating \(\Phi\). For every real \(y\),
\begin{equation}\label{eq:energy}
 \int_\D\|f_z(iy)\|^2\,d\omega\le1,\qquad
 \int_\D\|A'\|_{\rm HS}^2\|p\|^2\,d\omega\le eK .
\end{equation}
Indeed, put \(s=u^2y^2\), \(B=I+sD\), \(v=B^{-1}p\). Differentiation using \(\partial B=-sA'A^*\) gives
\begin{align*}
 \partial\bp(p^*B^{-1}p)
 &=\|B^{-1/2}(p'-(\partial B)v)\|^2+s\|A'^*v\|^2
   +s^2\|B^{-1/2}AA'^*v\|^2 .
\end{align*}
The middle term dominates \(\|f_z(iy)\|^2\) and \(B^{-1}\le I\). For the other estimate, put \(\theta=1-\operatorname{tr}(D)/K\). Since \(\sum_i d_i\le K\), \(0\le\theta\le1\). The mixed derivative of \(e^\theta\|p\|^2\) is
\(e^\theta(\|p'+(\partial\theta)p\|^2+\|A'\|_{\rm HS}^2\|p\|^2/K)\).
Integrate both identities.

\subsection{A potential bound for the moving poles}
For each \(z\), list the positive poles with multiplicity by
\[
 y_i=1/(u\sqrt{\lambda_i(D)}),
\]
omitting zero eigenvalues. The block caps imply
\[
 y_i\ge q/u,\qquad u^{-2}\#\{i:y_i\le x\}\le A_q(x).
\]
Indeed the actual count is bounded by summing the original block lengths with \(q^\ell/u\le x\); extending the lower end of that sum can only increase the bound.

Retain \(y_i\le2u\), and put \(B_z(w)=\prod_{y_i\le2u}(y_i-w)/(y_i+w)\).
Replace each retained point mass of weight \(u^{-2}\) by uniform area measure of the same mass on its disk of radius \(\rho=u^{-10}\). Denote the sum by \(\sigma_z\). For \(w\in\HH\), the mean inequality gives
\[
 u^2\U^{\sigma_z}(w)\le\sum_{y_i\le2u}G(w,y_i),
\]
with equality off the disks. At \(|w|\le u\), the average of each single kernel is \(O(\log u)\): the numerator is at most \(4u\), and the averaged negative logarithm of distance is at most \(-\log\rho+1/2\) by radial rearrangement.

The product \(B_z f_z\) is holomorphic in the half-disk \(\Re w>0,\ |w|<u\). For a retained pole the cancellation is
\[
 \frac{y_i-w}{y_i+w}\cdot\frac1{1-w^2/y_i^2}
 =\frac{y_i^2}{(y_i+w)^2}.
\]
It costs at most one averaged kernel even at a multiple pole. The remaining factors have modulus at most one; an unretained resolvent factor has modulus at most \(4/3\). Diagonalizing the Hermitian matrix \(D(z)\) at this point alone and bounding its functional calculus by the largest multiplier, we obtain
\begin{equation}\label{eq:log}
 \log\|B_z(w)f_z(w)\|\le \log Y_z+u^2(c'-\U^{\sigma_z}(w)),
\end{equation}
where
\[
 Y_z^2=1+\frac{\|A'\|_{\rm HS}^2\|p\|^2}{eK},\qquad
 c'=c_n+C\log u/u^2.
\]
Here \(C\) is an absolute constant large enough to absorb the lost kernel, \(|uw|\le u^2\), and fixed factors, since \(u^2c_n=\log K/2\).

For fixed \(z\), choose \(0\le\eta\le\sigma_z\) maximizing
\[
 c'\eta(\HH)-\tfrac12\iint G(v,w)\,d\eta(v)d\eta(w).
\]
The admissible measures form a weakly compact set on a compact subset of \(\HH\), and the energy is lower semicontinuous. All their potentials are continuous, by the uniform area density bound for fixed \(u,z\) and local integrability of the logarithm. Decreasing the measure on subsets of \(\eta\) gives \(\U^\eta\le c'\) on \(\supp\eta\). Increasing it on subsets of \(\sigma_z-\eta\) gives \(\U^\eta\ge c'\) on \(\supp(\sigma_z-\eta)\). The maximum principle off \(\supp\eta\), with zero boundary values on the imaginary axis and at infinity, now gives
\begin{equation}\label{eq:contact}
 \U^\eta\le c'\quad\text{in }\HH,\qquad
 \U^\eta=c'\quad\text{on }\supp(\sigma_z-\eta).
\end{equation}

Let \(P_w(y)=\Re w/(\pi|w-iy|^2)\) and define
\[
 H_z(w)=Y_z^2+\int_{\R} P_w(y)\|f_z(iy)\|^2\,dy,\qquad
 \psi_z=\tfrac12\log H_z.
\]
For fixed \(z\) the boundary data are bounded and continuous: if \(D(z)v=0\), the anti-analytic contraction \(A(\cdot)^*v\) attains its maximal norm at \(z\), so it is constant and \(A'(z)^*v=0\). Thus no term grows linearly at infinity. The function \(H_z\) is positive harmonic, so \(\psi_z\) is superharmonic. By \eqref{eq:energy} and Tonelli, \(\int_\D H_z(w)\,d\omega(z)\le3\).

In the half-disk cut along \(\supp(\sigma_z-\eta)\) consider
\[
 \log\|B_z f_z\|-\psi_z+u^2\U^{\sigma_z-\eta}.
\]
This is subharmonic. Its upper boundary values are at most zero on the imaginary axis by the Poisson formula and at most zero on the cut by \eqref{eq:log} and \eqref{eq:contact}. On the outer semicircle they are at most \(u^2c'\). The harmonic measure of that arc in the uncut half-disk, evaluated at \(t=1/u\), is \((4/\pi)\arctan(t/u)\), obtained from \((4/\pi)\Re\arctan(w/u)\). Comparison therefore costs only \(O_q(1)\); the two corners do not affect the bound, by boundedness above. As \(t\) lies outside the small disks, \(-\log|B_z(t)|=u^2\U^{\sigma_z}(t)\), so
\begin{equation}\label{eq:target}
 \log\|f_z(t)\|\le\psi_z(t)+u^2\U^\eta(t)+O_q(1).
\end{equation}

\subsection{Passage to the positive axis}
We claim, uniformly in \(z\) and the data, that
\begin{equation}\label{eq:proj}
 u^2\U^\eta(1/u)\le uV_q(c_n)+o(u).
\end{equation}
The radial mass through \(r\) is bounded by \(A_q(r+\rho)\) and the support starts at radius \(q/u-\rho\), so the radial cumulative bound is \(O_q(r^2)\). Also the mass in each annulus \(r\le |w|\le2r\) is bounded uniformly: on the support \(|\arg w|=O_q(u^{-9})\), so \(G(r,w)\) has a positive uniform lower bound in that annulus, and \eqref{eq:contact} applies. Hence \(\int |w|^{-3}d\eta(w)=O_q(u)\), and the inverse first moments have uniform tails as in Section~\ref{sec:finite}. Expansion at \(t=1/u\), with \(t/|w|\le1/q+o(1)\), gives
\[
 u^2\U^\eta(t)=2u\int\Re(1/w)\,d\eta(w)+O_q(1).
\]
If \eqref{eq:proj} failed, select a violating sequence with a fixed positive excess after dividing by \(u\), then a subsequence with \(c_n\to c\in[1,q^2]\) and a vague limit of the measures on \(\HH\). This limit is supported on the positive axis. The radial mass bound passes to \(A_q\) by right continuity, and \eqref{eq:contact} passes to \(\U\le c\) by lower semicontinuity. The inverse moments converge by the tail estimates. This contradicts \eqref{eq:V} and continuity of \(V_q\).

The right hand side of \eqref{eq:proj} is independent of the chosen maximizer. Thus no measurable choice of \(\eta\) is required. Applying \eqref{eq:target} and integrating \(H_z(t)\) yields
\begin{equation}\label{eq:cost}
 \|\bp(\Phi p)\|_{L^2(\omega)}
 \le \exp\{uV_q(c_n)+o(u)\}.
\end{equation}

\subsection{From a Hardy space estimate to a single analytic inverse}
Write \(f=\Phi p\) and let \(h\) be an anti-analytic polynomial vector with \(h(0)=0\). Set \(\xi=\Pi h\). Direct differentiation gives
\[
 \partial\xi=-\Phi A'\xi,\qquad
 \bp\xi\in\ker A,\qquad \partial f\in\operatorname{ran} A^*,
 \qquad\bp f\in\ker A.
\]
In particular \(f^*\bp f=\xi^*\partial\xi=0\). Green's formula applied to \(h^*f\), using \(h^*\bp f=\xi^*\bp f\) and \(\xi^*\partial f=0\), gives
\begin{equation}\label{eq:pair}
 \int_\T h^*f\,dm=\int_\D
 [(\bp\xi)^*\bp f-(\partial\xi)^*\partial f]\,d\omega .
\end{equation}
Differentiating the orthogonality identities gives
\[
 \partial\bp\|f\|^2=\|\partial f\|^2-\|\bp f\|^2,\qquad
 \partial\bp\|\xi\|^2=\|\bp\xi\|^2-\|\partial\xi\|^2 .
\]
Since \(\|\Phi\|\le\sqrt2\), \(\|\partial f\|_{L^2(\omega)}^2\le2+\|\bp f\|_{L^2(\omega)}^2\).

For the projection terms put \(\varphi=K+\log\det H\). The ordered caps give \(0\le\varphi\le K\), and differentiation of the determinant gives
\[
 \partial\bp\varphi=\operatorname{tr}(H^{-1}A'\Pi A'^*)=\|\Phi A'\Pi\|_{\rm HS}^2.
\]
For \(a=1+1/K\) we have
\begin{align*}
 \partial\bp(e^{a\varphi}\|\xi\|^2)
 &=e^{a\varphi}\big[a(\partial\bp\varphi)\|\xi\|^2-\|\partial\xi\|^2
       +\|\bp\xi+a(\bp\varphi)\xi\|^2\big]\\
 &\ge (a-1)\|\partial\xi\|^2 .
\end{align*}
Integrating this inequality and the unweighted identity bounds both derivative norms of \(\xi\) in \(L^2(\omega)\) by
\((1+K e^{K+1})^{1/2}\|\xi\|_{L^2(\T)}\).
Equations \eqref{eq:cost} and \eqref{eq:pair} now give
\[
 \left|\int_\T h^*f\,dm\right|\le M_n\|\Pi h\|_{L^2(\T)},\qquad
 \log M_n\le (K+T)/2+u V_q(c_n)+o(u).
\]

By Riesz representation on the closed span of the boundary vectors \(\Pi h\), there is a vector \(v\) in that span of norm at most \(M_n\) representing this conjugate-linear functional. Then \(Av=0\) almost everywhere, and \(f-v\) is orthogonal to the strictly negative modes. This gives an \(H^2\) solution of \(Ax=p\) of norm at most \(M_n+\sqrt2\). By homogeneity, duality and density of polynomials, multiplication by \(A\) satisfies
\(T_A T_A^*\ge\delta^2 I\), \(\delta=(M_n+\sqrt2)^{-1}\):
test \(T_A^*b\) against these solutions for each unit polynomial \(p\) to bound \(|\langle p,b\rangle|\).

For completeness the resulting multiplier step is short. Testing on Szeg\H{o} kernels makes
\[
 \frac{A(z)A(w)^*-\delta^2I}{1-z\bar w}=L(z)L(w)^*
\]
a positive kernel, with a Gram factor \(L\) obtained by completing the kernel span. The identity gives an isometry on the span taking
\((A(w)^*v,\bar w L(w)^*v)\) to \((\delta v,L(w)^*v)\). Extend it by zero on the orthogonal complement and denote the blocks of its adjoint by \(U_{ij}\). Taking adjoints in the defining identity gives
\(A(z)U_{11}+zL(z)U_{21}=\delta I\) and \(L(z)=A(z)U_{12}+zL(z)U_{22}\).
Consequently
\[
 S(z)=U_{11}+zU_{12}(I-zU_{22})^{-1}U_{21}
 \quad\text{satisfies}\quad A(z)S(z)=\delta I.
\]
With \(b=(I-zU_{22})^{-1}U_{21}v\), the block contraction sends \((v,zb)\) to \((S(z)v,b)\), so \(S\) is contractive. Thus \(S/\delta\) is the required analytic right inverse. Passing to a locally uniform subsequential limit as the original dilation tends to one proves Theorem~\ref{th:matrix}.

\section{Scope of the estimates}
Theorem~\ref{th:product} identifies the whole scalar response by a variational formula. Theorem~\ref{th:period} rules out a constant normalized response, without specifying its smallest period or a closed form on a fundamental interval. The exact first activation of the decimal cap remains open. The derivative for fixed bands does not determine the derivative at a moving edge of the staircase problem.

The matrix proof uses the pole counts and a potential inequality as necessary constraints. A converse would have to produce an analytic family whose moving eigenspaces and determinants jointly realize the gain of the finite products. Selecting optimal poles separately at each point of the disk does not provide such a family.

\paragraph{Verification and use of AI.}
A separate integer-interval script checks the strict inequalities in the phase comparisons. A Lean file checks selected algebraic implications of the two-band and decimal-cap certificates. Neither check formalizes the analytic proofs. AI tools contributed to the development of the arguments, the manuscript and the verification code. Independent human verification of the full argument is pending.

\end{document}